\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,booktabs}
\usepackage[width=160mm,height=242mm,centering]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={An improved lower bound for the density of ball coverings in three dimensions},
  pdfauthor={Wren Aquila},
  pdfsubject={Discrete geometry, December 2026},
  pdfkeywords={sphere covering, Delaunay tetrahedron, simplex bound, 52C17, 52C07}
}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\mathrm{d}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\vol}{vol}

\title[Ball coverings in three dimensions]{An improved lower bound for the density\\
  of ball coverings in three dimensions}
\author{Wren Aquila}
\date{December 2026}

\begin{document}
\begin{abstract}
Every covering of Euclidean three-space by unit balls has lower density
greater than \(1.43271779978\). This improves the simplex bound of Coxeter,
Few and Rogers, which is \(1.432282\) to six decimal places.
The ratio of \(4\pi\) to the solid angle at a vertex of a regular
tetrahedron is about \(22.794665\). We turn this nonintegral count
into a density gap by rounding the relative volumes of the Delaunay
tetrahedra at each site to zero or one. A convexity estimate summed over the
four corners controls the rounding error even for arbitrarily thin
tetrahedra.
\end{abstract}
\maketitle

\section{The covering problem}

Write \(B^3\) for the closed Euclidean unit ball, of volume
\(\kappa=4\pi/3\). For a covering by translates with centres \(P\), put
\[
 \underline\rho(P)=\liminf_{R\to\infty}
    \frac{\kappa\,\#(P\cap R B^3)}{\vol(R B^3)}, \qquad
 \vartheta(B^3)=\inf_{P+B^3=\R^3}\underline\rho(P).
\]
We count centres with multiplicity. Infinitely many in a bounded set
give infinite lower density. Equivalently one can average the covering
multiplicity over \(RB^3\), since its integral lies between the two
centre counts at radii \(R-1\) and \(R+1\), each multiplied by \(\kappa\).
The theorem also holds with cubes as observation windows.

\begin{theorem}\label{thm}
Every covering of \(\R^3\) by unit balls satisfies
\[
  \underline\rho(P)\ \ge\ \vartheta(B^3)\ >\ 1.43271779978 .
\]
\end{theorem}

Kershner \cite{K} proved in 1939 that the triangular lattice gives
the least covering density in the plane, \(2\pi/(3\sqrt3)\). In 1954
Bambah \cite{B} proved that the body-centred cubic lattice minimises
covering density among lattices in three dimensions. Its density is
\(5\sqrt5\,\pi/24\approx1.463503\). Optimality among all coverings
remains conjectural
\cite[p.~51, Conjecture~5]{BMP}.

In 1959 Coxeter, Few and Rogers \cite{CFR} proved the simplex bound for
general coverings. In dimension three it gives the lower bound
\[
 d_*=\frac{3\sqrt3}{2}\bigl(3\arccos(1/3)-\pi\bigr)
      \approx 1.432281998949 .
\]
See the surveys of G.~Fejes T\'oth \cite{F1,F2} and
B\"or\"oczky \cite[Theorem~8.2.1]{Bo}.
Larsen and Schmidt \cite[Section~2.5]{LS} and Jones and McPartlon
\cite[Section~1.2]{JM} note that, since regular simplices do not tile
space in three or more dimensions, the bound is not attained there.
To our knowledge, no explicit improvement of this bound for unrestricted
coverings in three dimensions has been stated before. Theorem~\ref{thm}
raises it by about \(4.4\cdot10^{-4}\) and closes about \(1.4\%\) of the
gap to the body-centred cubic covering.

The regular tetrahedron of circumradius one gives equality in the
local simplex bound. Yet no whole number of its corners can fill
the space around a vertex. Counting all incident tetrahedra would give as much weight to
a sliver as to a regular tetrahedron. Instead we count only those of
at least half the maximum volume. The cost of this rounding is controlled
by a local inequality in which each corner can use a different parameter.
No uniform bound on the number of neighbours is needed.

In improving Rogers' simplex bound for sphere packings in three
dimensions, Muder \cite{M} showed that the sum of the cone volume
bounds over the faces of a Voronoi cell is minimised at thirteen faces.

\section{Periodic coverings and vertex stars}\label{sec:stars}

\subsection*{Reduction to a period}
Suppose that every periodic covering with finitely many sites per period
has density at least \(D\). The balls meeting a closed cube of side \(l\)
cover it. Repeat their centres with period \(l\) along each axis and
discard repetitions modulo the period. This gives a periodic covering,
and the original centres used lie in the concentric cube of side \(l+2\).
Consequently every such larger cube contains at least \(Dl^3/\kappa\)
centres. Tile space by half-open cubes of side \(l+3\), each containing
one of these closed cubes. For fixed \(l\) the tiles wholly inside a
growing ball or cube occupy a fraction tending to one. Thus the lower
density is at least \(D(l/(l+3))^3\). Let \(l\) tend to infinity.

\subsection*{Delaunay cells}
Take a periodic covering with distinct sites, \(N\) per period of volume
\(W\). For each empty sphere (one whose open ball contains no site), take
the convex hull of all sites on the sphere. The three-dimensional
hulls are the full-dimensional Delaunay cells. The centres of their
spheres are the Voronoi vertices. Since each such
centre is covered, the corresponding radius is at most one.

Here is a short proof that these cells tile space. Lifting \(p\) to
\((p,|p|^2)\) makes the cells projections of lower facets of the convex
hull, since expanding an empty sphere's equation gives a lower supporting
plane. Thus interiors are disjoint. To see coverage, fix \(x\) and maximise
\(\operatorname{dist}(c,P)^2-|c-x|^2\) over \(c\). This function tends
to \(-\infty\) at infinity and locally is the minimum of finitely many
affine functions with gradients \(2(x-p)\). At a maximum the convex
hull of the active gradients contains zero, since otherwise a separating
direction increases them all. Hence \(x\) lies in the hull of the nearest
sites. The hulls are locally finite by the radius bound, so the
full-dimensional ones alone cover by closure.

Triangulate each cell without new vertices, for instance by coning
from a vertex to the triangulated facets not containing it. Repeat by
translation. Every resulting tetrahedron is inscribed in the empty
sphere of its cell. No site lies in a cell except as a vertex, by strict
convexity of the ball. Thus the tetrahedra incident to a site, its
\emph{star}, have solid angles there summing to \(4\pi\), even if the
triangulations on a shared face differ. We count incidences modulo the
period with multiplicity.

\subsection*{Normalisation}
For the regular tetrahedron of circumradius one the volume and the
solid angle at one vertex are
\[
 V_*=\frac{8}{9\sqrt3},\qquad
 w=3\arccos(1/3)-\pi=2\arctan(\sqrt2/5).
\]
These follow from the edge length \(\sqrt{8/3}\) and spherical excess
with dihedral angle \(\theta=\arccos(1/3)\).
Here \(\tan(\theta/2)=1/\sqrt2\) gives \(\tan(3\theta/2)=-5/\sqrt2\),
so \(\tan(w/2)=\sqrt2/5\) with \(0<w<\pi\). Set
\[
 L=\frac{4\pi}{w}=22.794665\ldots,\qquad
 v=v(T)=\frac{\vol T}{V_*},\qquad y_i=y_i(T)=\frac{\Omega_i(T)}w ,
\]
where \(\Omega_i(T)\) is the solid angle at vertex \(i\) of \(T\).
Then \(\sum_{T\ni i}y_i=L\), and \(0<v\le1\) as shown below.

Any periodic division of tetrahedron volumes among the four vertices
gives star totals \(S_i\) with \(\sum_i S_i=W\). Thus
\(\rho=\kappa N/W\ge\kappa/\max_i S_i\).
Here we bound the average directly. Give each vertex a quarter of each
incident volume. Then \(S_i=LV_*z_i/4\), where
\[
 z_i=\frac1L\sum_{T\ni i}v,\qquad
 \bar z=\frac1N\sum_i z_i=\frac{4W}{NLV_*}.
\]
As \(d_*=4w/(3V_*)\), the normalised deficit and the density satisfy
\begin{equation}\label{eq:density}
 \delta=1-\bar z=\frac1{NL}\sum_T\sum_{i\in T}(y_i-v),
 \qquad \rho=\frac{d_*}{1-\delta}.
\end{equation}

\section{Rounding and the two counts}\label{sec:round}
Round \(v\) to the nearer of zero and one, rounding ties up.
Write \(e(v)=\min(v,1-v)\) for the error. The two integers bracketing
\(L\) determine the parameters
\[
 a=22/L,\qquad b=23/L,\qquad q=a^{2/3},\qquad r=b^{2/3} .
\]
Put \(C=1/25\). For \(t>0\) and \(\gamma\in\{0,1/4\}\) define
\[
 F_t(z)=1-t^{5/2}+\sigma_t z,\qquad
 \sigma_t=\tfrac52(t-1)+\gamma(t-1)^2 .
\]
For \(\gamma=0\) and fixed \(z>0\), the maximiser is \(t=z^{2/3}\),
giving \(q,r\) at \(a,b\). We keep these parameters in the sharpening
with \(\gamma=1/4\).

\begin{lemma}\label{lem:local}
Let \(T\) be a nondegenerate tetrahedron of circumradius at most one.
For arbitrary \(t_i\in[q,r]\) at its four corners and either value of
\(\gamma\),
\begin{equation}\label{eq:local}
 \sum_{i\in T}(y_i-v)\ \ge\
 \sum_{i\in T}\bigl(y_i F_{t_i}(v/y_i)+C e(v)\bigr).
\end{equation}
\end{lemma}

Taking all \(t_i=1\) strengthens the simplex inequality to
\(\sum_i y_i\ge4v+4C e(v)\). For a uniform improvement we let each
site choose its own parameter.

\begin{proof}[Proof of Theorem~\ref{thm} assuming the lemma]
At site \(i\) put
\[
 k_i=\#\{T\ni i:v(T)\ge1/2\},\qquad
 e_i=\frac1L\sum_{T\ni i}e(v).
\]
Then \(|z_i-k_i/L|\le e_i\). Use \(t_i=q\) throughout the star if
\(k_i\le22\), and \(t_i=r\) if \(k_i\ge23\).
As \(F_{t_i}\) is affine and \(\sum_{T\ni i}y_i=L\), summing
\eqref{eq:local} and regrouping by sites gives
\begin{equation}\label{eq:sum}
 \delta\ \ge\ \frac1N\sum_i \bigl(F_{t_i}(z_i)+C e_i\bigr).
\end{equation}
Let \(G(z)=\beta+\alpha(z-1)\) be the line through
\((a,F_q(a))\) and \((b,F_r(b))\). For each \(\gamma\) the scalar
estimates in Section~\ref{sec:arithmetic} give
\begin{equation}\label{eq:gaps}
 0<\alpha-\sigma_q<C,\qquad 0<\sigma_r-\alpha<C,\qquad
 0<\beta<1+\alpha .
\end{equation}
Thus \(F_q\ge G\) to the left of \(a\), and \(F_r\ge G\) to the right
of \(b\). No integer multiple of \(1/L\) lies strictly between \(a\)
and \(b\). Hence \(F_{t_i}-G\) is nonnegative at \(k_i/L\) and decreases
by at most \(C e_i\) on moving to \(z_i\). By \eqref{eq:sum},
\(\delta\ge G(\bar z)=\beta-\alpha\delta\). It follows that
\begin{equation}\label{eq:bound}
 \rho\ \ge\ D_\gamma:=\frac{d_*}{1-\beta/(1+\alpha)} .
\end{equation}
We get \(D_0>1.43266633043\) and \(D_{1/4}>1.43271779978\).
The periodic reduction preserves the full constant \(D_{1/4}\), so
the strict inequality survives the limit.
\end{proof}

\section{The local estimate}\label{sec:local}

Let \(\av{\cdot}\) denote the mean over the four corners.
Lemma~\ref{lem:local} is equivalent to
\begin{equation}\label{eq:goal}
 \av{t_i^{5/2}y_i}/v-\tfrac52\bar t+\tfrac32
 \ \ge\ C e(v)/v+\gamma\av{(t_i-1)^2},\qquad
 \bar t=\av{t_i}.
\end{equation}

\subsection*{Shape and volume}
Let \(\eps_i\) be the four sign vectors in three coordinates with product
of signs \(+1\). The \(p_i=\eps_i/\sqrt3\) form a regular tetrahedron.
With the circumcentre of \(T\) at zero, write its vertices as
\(g+A p_i\). Set
\[
 M=A^{\mathsf T}A,\quad s=\tr(M)/3,\quad
 c=(M_{23},M_{31},M_{12})^{\mathsf T},\quad
 d_j=M_{jj}-s,\quad \Delta=\sum_j d_j^2 .
\]
The squared radii are
\(|g|^2+s+\tfrac23\eps_i^{\mathsf T}(c+\sqrt3 A^{\mathsf T}g)\).
Since they are equal and at most one,
\begin{equation}\label{eq:sign}
 s+|g|^2\le1,\qquad c=-\sqrt3 A^{\mathsf T}g,\qquad
 |c|^2\le3\tr(M)|g|^2\le9(1-s).
\end{equation}
The arithmetic-geometric mean inequality gives
\(v=|\det A|=\sqrt{\det M}\le s^{3/2}\le1\).

Put \(B=M-sI\). Then \(-\det B\le s\tr(B^2)/6\). Indeed, if
\(\det B<0\), its eigenvalues are \(-\mu,\nu,\mu-\nu\) with \(0\le\nu\le\mu\le s\).
Thus \(-\det B\le\mu^3/4\) and \(\tr(B^2)\ge3\mu^2/2\).
Expanding \(v^2=s^3-s\tr(B^2)/2+\det B\) gives
\[
 1-v^2\le3(1-s)+\tfrac23(\Delta+2|c|^2).
\]
Splitting at \(v=1/2\) gives \(e(v)\le\tfrac43 v(1-v^2)\), whence
\begin{equation}\label{eq:rounding}
 \frac{e(v)}v\le 4(1-s)+\tfrac89\Delta+\tfrac{16}9|c|^2
 \le 20(1-s)+\tfrac89\Delta .
\end{equation}
The factor \(v\) in the estimate for \(e(v)\) is essential for small
tetrahedra.

\subsection*{Solid angles}
Take \(\lambda\) uniform on the triangle
\(\lambda_j\ge0,\ \sum_{j=1}^3\lambda_j=1\) and denote expectation
by \(\E_0\). Put \(u_j=1-\lambda_j\), \(U=\sum_j u_j^2\). At \(p_i\)
index the three other vertices by the coordinate in which their sign
agrees with \(\eps_i\). The vector from \(p_i\) to their barycentric
combination is \(-2 f_i/\sqrt3\), where \(f_{ij}=\eps_{ij}u_j\). Define
\[
 Q_i=\frac{f_i^{\mathsf T}M f_i}{U},\qquad
 X=\av{Q_i}=\sum_j M_{jj}\frac{u_j^2}{U}.
\]

For incident edge vectors \(e_1,e_2,e_3\), radial projection of the
opposite face onto the unit sphere has area element
\[
 \frac{|\det(e_1,e_2,e_3)|}{|\sum_j\lambda_j e_j|^3}
      \,\dd\lambda_1\,\dd\lambda_2 .
\]
Indeed, for \(f=\sum_j\lambda_j e_j\) take the absolute triple product
of \(f/|f|\) and its two derivatives. Terms parallel to \(f\) drop out,
leaving \(|\det(f,e_1-e_3,e_2-e_3)|/|f|^3\).
Uniform probability has density two in these coordinates. Since
\(3V_*(2/\sqrt3)^{-3}=1\), the regular case gives
\(\E_0 U^{-3/2}=w\). The map \(A\) multiplies the numerator by \(v\)
and the denominator by \(Q_i^{3/2}\). Thus, with
\(\E Z=\E_0(ZU^{-3/2})/w\),
\begin{equation}\label{eq:angle}
 y_i=v\,\E Q_i^{-3/2},\qquad \E X=s,\qquad 0<X\le2 .
\end{equation}
Here the mean follows by symmetry. Since \(u_j\le1\) and
\(\sum_j u_j=2\), we have \(U\ge u_j^2+(2-u_j)^2/2\ge3u_j^2/2\).
Now \(\tr M\le3\) gives the upper bound on \(X\).

\subsection*{Variation of the diagonal part}
Set \(H=(u_1^2-u_2^2)^2/2\). Expanding the square using
\(\sum_j d_j=0\) and permutation symmetry gives
\[
 \E(X-s)^2=\Delta\,\E(H/U^2)
           =\frac{\Delta}{w}\E_0(HU^{-7/2}).
\]
The formula \(\E_0\prod_j\lambda_j^{k_j}
=2\prod_j k_j!/(2+\sum_j k_j)!\) gives
\[
 P_0=\E_0 H=\E_0(u_1^4-u_1^2u_2^2)=\frac{11}{90},\qquad
 P_1=\E_0(HU)=\E_0(u_1^6-u_1^2u_2^2u_3^2)=\frac{97}{504}.
\]
Applying Jensen's inequality with weight \(H/P_0\) yields
\begin{equation}\label{eq:spread}
 \E(X-s)^2\ge\frac{P_0}{w}(P_1/P_0)^{-7/2}\Delta
       \ge K\Delta,\qquad K=\frac9{200}.
\end{equation}

\subsection*{The basic estimate}
For \(t,x>0\) write
\[
 D(t,x)=t^{5/2}x^{-3/2}-\tfrac52t+\tfrac32x .
\]
It is jointly convex since the nonlinear term is the perspective
\(x(t/x)^{5/2}\) of a convex function. We use
\begin{equation}\label{eq:J}
 D(t,x)\ge J(x-t)^2\qquad(q\le t\le r,\ 0<x\le2),\qquad
 J=\frac{21}{25}.
\end{equation}
Indeed \(D\) and \(D_x\) vanish at \(x=t\), and
\(D_{xx}=(15/4)t^{5/2}x^{-7/2}\) decreases with \(x\).
For \(x\ne t\), Taylor's formula gives
\(D(t,x)/(x-t)^2=\int_0^1(1-z)D_{xx}(t,t+z(x-t))\,\dd z\).
The integral extends the quotient continuously to \(x=t\) and is
smallest at \(x=2\), where Section~\ref{sec:arithmetic} bounds it.

By \eqref{eq:angle}, the left side of \eqref{eq:goal} equals
\(\E\av{D(t_i,Q_i)}+\tfrac32(1-s)\).
Apply Jensen's inequality over the signs at fixed \(u\), then
\eqref{eq:J} and \eqref{eq:spread}, to obtain
\begin{equation}\label{eq:basic}
 \E\av{D(t_i,Q_i)}\ge\E D(\bar t,X)
 \ge J\E(X-\bar t)^2\ge JK\Delta+J(s-\bar t)^2 .
\end{equation}
Only \(X\) needs to be at most two. By \eqref{eq:rounding}, subtracting
\(C e(v)/v\) from the left side of \eqref{eq:goal} leaves at least
\begin{equation}\label{eq:slack}
 (JK-8C/9)\Delta+(3/2-20C)(1-s) .
\end{equation}
Both coefficients are positive. This proves the lemma for \(\gamma=0\).

\subsection*{The sharpening}
Let \(\gamma=1/4\). If \(\Delta\ge1/16\) or \(1-s\ge1/5000\),
\eqref{eq:slack} is at least \(0.00014\), whereas
\(\gamma\max\{(1-q)^2,(r-1)^2\}<0.000137\). This proves
\eqref{eq:goal} in that case. Otherwise, by \eqref{eq:sign},
\[
 \|M-I\|_{\rm op}\le 1-s+\sqrt{\Delta+2|c|^2}
 <\frac1{5000}+\sqrt{\frac1{16}+\frac{18}{5000}}<0.26.
\]
Thus \(Q_i,X\in[\ell,h]=[0.74,1.26]\), and
\(|c|^2=3|A^{\mathsf T}g|^2\le3h(1-s)\).

We retain the difference in the first step of \eqref{eq:basic}.
The linear part of \(D\) contributes nothing to this difference.
At fixed \(u\), the numbers \(t_i/Q_i\) with weights \(Q_i/(4X)\)
have mean \(\bar t/X\). On their convex hull the second derivative
of \(z^{5/2}\) is at least \((15/4)\sqrt{q/h}\). Taylor's inequality
at the mean, multiplied by \(X\), gives
\begin{align}
 \av{D(t_i,Q_i)}-D(\bar t,X)
 &\ge \tfrac{15}8\sqrt{q/h}
       \av{\frac{(t_i-\bar t Q_i/X)^2}{Q_i}} \notag\\
 &\ge \tfrac54\av{(t_i-\bar t Q_i/X)^2} .\label{eq:jensen}
\end{align}
Here \(\frac{15}{8h}\sqrt{q/h}>5/4\). The three signs in \(Q_i-X\)
are pairwise orthogonal under corner averaging, so by symmetry
\[
 \E\av{(Q_i-X)^2}=4|c|^2\E\frac{u_1^2u_2^2}{U^2}
 \le\tfrac49|c|^2 .
\]
Indeed, the pair products of the three numbers \(u_j^2/U\) have equal
means and sum to at most \(1/3\).

Split \(t_i-\bar t=(t_i-\bar t Q_i/X)+\bar t(Q_i-X)/X\).
Using \((\xi+\eta)^2\le5\xi^2+5\eta^2/4\) and taking expectations, we obtain
\[
 \gamma\av{(t_i-\bar t)^2}\le
 \tfrac54 \E\av{(t_i-\bar t Q_i/X)^2}
 +\frac5{16}\frac{r^2}{\ell^2}\frac49(3h)(1-s).
\]
For the mean, subtract \((\bar t-s)^2\) from \((\bar t-1)^2\).
The difference is \((1-s)(1+s-2\bar t)\le2(1-q)(1-s)\). Hence
\[
 \gamma(\bar t-1)^2\le J(s-\bar t)^2+\tfrac12(1-q)(1-s).
\]
The two left sides sum to \(\gamma\av{(t_i-1)^2}\).
Combine \eqref{eq:basic} with the extra term from \eqref{eq:jensen}
and use the first inequality in \eqref{eq:rounding}. The required
coefficient of \(\Delta\) is \(8C/9<JK\). That of \(1-s\) is
\[
 \frac5{16}\frac{r^2}{\ell^2}\frac49(3h)+\frac{1-q}{2}
       +C\left(4+\frac{16}9(3h)\right)<1.411<\frac32 .
\]
This proves \eqref{eq:goal} and completes the proof of the lemma.
\hfill\(\square\)

\section{Scalar bounds}\label{sec:arithmetic}

Use rational intervals and Machin's formula
\(\pi=16\arctan(1/5)-4\arctan(1/239)\).
For arctangents on \([0,1)\) take 32 terms of the alternating series
at the lower endpoint and 33 at the upper. For square and cube roots,
128 bisections give rational bounds whose powers bracket each endpoint.
In particular,
\[
 0.976621<q<0.976622,\qquad 1.005996<r<1.005997,\qquad
 P_0(P_1/P_0)^{-7/2}/w>0.04524 .
\]
For \eqref{eq:J} substitute each interval
\(t=[j/1000,(j+1)/1000]\), \(976\le j\le1005\), into
\[
 \frac{D(t,2)}{(2-t)^2}
   =\frac{3+t^2\sqrt t/(2\sqrt2)-5t/2}{(2-t)^2}.
\]
The least lower endpoint exceeds \(0.8489\). For the secant use
\(\alpha=(F_r(b)-F_q(a))/(b-a)\), \(\beta=F_q(a)+\alpha(1-a)\).
The entries below are rounded down, each with error less than one
unit in its last place.
\begin{center}
\small
\begin{tabular}{@{}crrccc@{}}
\toprule
\(\gamma\)&\(\alpha\)&\(\beta\)&\(\alpha-\sigma_q\)&
 \(\sigma_r-\alpha\)&\(D_\gamma\)\\
\midrule
\(0\)&\(-0.021637\)&\(0.000262\)&\(0.036809\)&\(0.036627\)&\(1.432666330431612\)\\
\(1/4\)&\(-0.024437\)&\(0.000296\)&\(0.033873\)&\(0.039436\)&\(1.432717799787235\)\\
\bottomrule
\end{tabular}
\end{center}
Run \mbox{\texttt{python3 -I -B anc/verify.py}} in the source directory.
Standard output reproduces \texttt{anc/bounds.csv}. The script uses only the standard
library. It includes the moments, the sharpening and the example below.

\section{A limit of the counting argument}\label{sec:limit}

Keep \(a=22/L\) and \(b=23/L\). Choose any \(C>0\) and two lines
\(F_q,F_r\) of slopes \(\sigma_q,\sigma_r\). For every tetrahedron as in Lemma~\ref{lem:local},
suppose \eqref{eq:local} holds for all choices \(t_i\in\{q,r\}\)
with \(F_{t_i}\) replaced by the corresponding one of these lines.
If the secant through \((a,F_q(a))\) and \((b,F_r(b))\) satisfies
\eqref{eq:gaps} with the same \(C\), the bound in \eqref{eq:bound}
is below \(1.4331\). We prove this using a weighted list.

Use only tetrahedra with \(v>1/2\). Label each corner by \(k=22\) or
\(23\), with \(t_{22}=q,\ t_{23}=r\). Write
\(N_k,Y_k,V_k\) for the weighted sums of \(1,y_i,v\) over corners of
label \(k\). Suppose \(N_k/Y_k=k/L\) for both labels. The contribution
of label \(k\) to the right side of the summed local inequality is
\[
 Y_k F_{t_k}(V_k/Y_k)+C(N_k-V_k)\ \ge\ Y_k G(V_k/Y_k),
\]
since \(F_{t_k}=G\) at \(N_k/Y_k\) and their slopes differ by at most
\(C\). With \(Y=\sum_k Y_k\) and
\(V=\sum_k V_k\) we get \(Y-V\ge YG(V/Y)\), so the lower bound
in \eqref{eq:bound} is at most \(d_*Y/V\).

Set \(u=0.3147\). Give weight one to the tetrahedron with apex at the
north pole and equilateral base inscribed in the circle of the unit
sphere at height \(-u\). Label the apex \(22\) and the base vertices \(23\).
The volume ratio is \(v=27(1-u)(1+u)^2/32\). For the interior dihedral
angles \(\phi\) at a lateral edge and \(\psi\) at a base edge, taking dot
products of the face normals gives
\[
 \cot\phi=\frac{1+3u}{\sqrt{24(1+u)}},\qquad
 \cot\psi=\sqrt{\frac{1-u}{4(1+u)}} .
\]
The normalised solid angles are \(x=(3\phi-\pi)/w\) at the apex and
\(y=(\phi+2\psi-\pi)/w\) at each base vertex. Add regular tetrahedra of
circumradius one with all labels \(22\) or all labels \(23\), of
respective weights \(m/4,n/4\), where
\[
 m=\frac{x-1}{L/22-1}-1,\qquad
 n=3\left(\frac{1-y}{1-L/23}-1\right).
\]
These weights give exactly the required ratios. Using
\(\phi=\pi/2-\arctan(\cot\phi)\) and likewise for \(\psi\), the intervals
give \(v>0.999\), \(m>0\), \(n>0\) and
\[
 d_*\,\frac{Y}{V}=d_*\,\frac{x+3y+m+n}{4v+m+n}
 =1.4330916282\ldots<1.4331 .
\]
The list need not arise from a covering. It limits only the deduction
from the local inequality and these two counts.

\end{document}